\documentclass[a4paper, 10pt, reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage{xcolor,etoolbox}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\supp}{supp}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathsf D}
\newcommand{\Lset}{\mathsf L}

\begin{document}

\title[The catenary degree of groups of rank two]{The catenary degree of finite abelian groups of rank two with distinct invariant factors}
\author{Wenkai Yang}
\address{Center for Combinatorics \\ Nankai University, Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\renewcommand{\keywordsname}{Keywords}
\date{}

\begin{abstract}
Let $G$ be a finite abelian group with $|G|\ge 3$ and let $\B(G)$ be the monoid of zero-sum sequences over $G$.
Among the length sets of $\B(G)$ we consider those containing $2$.
The maximum of $\min(L\setminus\{2\})$ over all such length sets $L$ is denoted by $\daleth(G)$, where $\min\emptyset=0$.
The present paper determines the precise values of $\daleth(G)$ and of the catenary degree $\mathsf c(G)$ of $\B(G)$ for groups of rank two with distinct invariant factors.
If $G=C_m\oplus C_n$ with $2\le m\mid n$ and $m<n$, then $\daleth(G)=\mathsf c(G)=n$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group with $|G|\ge 3$ and let $\B(G)$ be the monoid of zero-sum sequences over $G$.
The irreducible elements of $\B(G)$ are the minimal zero-sum sequences over $G$, and we denote by $\A(G)$ the set of all these sequences.
Every nontrivial $S\in\B (G)$ has a factorization into minimal zero-sum sequences, and its \emph{length set} is
\[
 \Lset(S)=\{k\in\N\colon S=W_1\cdot \ldots \cdot W_k \ \text{with}\ W_1,\ldots,W_k\in\A(G)\} \,,
\]
where $\N$ denotes the set of positive integers.
We set $\Lset(1)=\{0\}$ and call $\mathcal L(G)=\{\Lset(S)\colon S\in\B(G)\}$ the \emph{system of length sets} of $G$.
The \emph{set of distances} $\Delta (G)$ consists of all successive distances occurring in length sets of $G$.

The \emph{catenary degree} $\mathsf c (G)$ is the smallest nonnegative integer $N$ with the following property.
Any two factorizations of an element $S\in\B(G)$ can be joined by a chain of factorizations of $S$ such that, in each step, at most $N$ factors are replaced by at most $N$ factors.
In their study of the catenary degree of Krull monoids, Geroldinger, Grynkiewicz and Schmid \cite{Ge-Gr-Sc11a} introduced the auxiliary invariant
\[
 \daleth(G)=\max\big\{\min(L\setminus\{2\})\colon 2\in L\in\mathcal L(G)\big\} \,,
\]
with the convention that $\min\emptyset=0$.
Thus, in order to determine $\daleth(G)$, it suffices to study length sets of products of two minimal zero-sum sequences.
For groups of rank two the three invariants are related as follows.

\begin{lemma}\label{lem:catenary}
Let $G=C_m\oplus C_n$ with $2\le m\mid n$.
Then $\daleth(G)=2+\max\Delta(G)=\mathsf c(G)$.
\end{lemma}
\begin{proof}
The inclusion $\B(G)\hookrightarrow\F(G)$ into the free abelian monoid with basis $G$ is a divisor theory with class group $G$ and a prime divisor in each class.
Since the Davenport constant of $G$ is $1+(m-1)+(n-1)$ by \cite[Theorem~3.1]{Ga-Ge06a}, the assertion follows from \cite[Corollary~4.1 and Part~1 of the subsequent remark]{Ge-Gr-Sc11a}.
\end{proof}

Let $G=C_m\oplus C_n$ with $2\le m\mid n$.
In case $n\ge3$ and $e\in G$ has order $n$, the only minimal zero-sum sequences over $\{e,-e\}$ are $e^n$, $(-e)^n$, and $e(-e)$.
Thus $\Lset(e^n(-e)^n)=\{2,n\}$, whence $\daleth(G)\ge n$.
More generally, it follows from \cite[Proposition~4.1, Part~3]{Ge-Gr-Sc11a} that $\daleth(G)\ge\max\{n,1+\lfloor m/2\rfloor+\lfloor n/2\rfloor\}$.
By Lemma~\ref{lem:catenary}, the following conjecture is equivalent to the rank two case of the problem on the maximum of the set of distances in Schmid's survey \cite[Problem~5.7 of the preprint arXiv:1511.08080]{Sc16a}.

\begin{conjecture}\label{conj:ranktwo}
Let $G=C_m\oplus C_n$ with $2\le m\mid n$.
Then $\daleth(G)=n+1$ if $m=n$ is even and $\daleth(G)=n$ otherwise.
\end{conjecture}

Suppose that $m<n$.
For $m=2$, Geroldinger and Zhong \cite[Theorem~1.1]{Ge-Zh15a} obtained $\mathsf c(G)=\D(G)-1=n$.
For $m=3$, we have $n\ge6$ and $G$ is neither cyclic nor an elementary $2$-group.
Furthermore, $G$ is isomorphic neither to $C_2\oplus C_{2s}$ nor to $C_2^{s-1}\oplus C_4$ for any $s\ge2$.
Thus $\mathsf c(G)\le\D(G)-2=n$ by \cite[Theorem~A and Theorem~1.1]{Ge-Zh15a}, whence $\mathsf c(G)=n$ by Lemma~\ref{lem:catenary} and the lower bound for $\daleth(G)$.

For $n\ge8m$, the equality $\daleth(G)=n$ also follows from the upper bound of Geroldinger, Grynkiewicz and Schmid \cite[Theorem~5.1]{Ge-Gr-Sc11a}.
Indeed, let $q=\lfloor n/2\rfloor+1$.
Then $q<mn<q^2$, whence $\lfloor\log_q(mn)\rfloor=1$, and $mn/q<2m$.
Thus their bound yields
\[
 \daleth(G)\le\max\left\{n,\frac{1}{3}\left(2(m+n-1)+\left\lfloor\frac n2\right\rfloor+\frac{mn}{q}\right)\right\}=n \,.
\]
In the current paper we prove Conjecture~\ref{conj:ranktwo} for all groups of rank two with distinct invariant factors.

\begin{theorem}\label{thm:main}
Let $G=C_m\oplus C_n$ with $2\le m\mid n$ and $m<n$.
Then $\daleth(G)=n$.
\end{theorem}

By Lemma~\ref{lem:catenary} and Theorem~\ref{thm:main}, we have $\mathsf c(G)=n$ and $\max\Delta(G)=n-2$.
Since $\Delta(G)$ is an interval with minimum one by a result of Geroldinger and Yuan \cite{Ge-Yu12a}, it follows that
\[
 \Delta(C_m\oplus C_n)=[1,n-2]\qquad\text{whenever}\quad 2\le m\mid n\ \text{ and }\ m<n \,.
\]

In the proof of Theorem~\ref{thm:main} we assume to the contrary that $\daleth(G)>n$.
Then there exist $U,V\in\A(G)$ such that $k=\min(\Lset(UV)\setminus\{2\})>n$.
In a factorization $W_1\cdot \ldots \cdot W_k$ of $UV$, each $W_i$ with $|W_i|=2$ is of the form $g(-g)$ with $g\mid U$ and $-g\mid V$.
Thus there are at most $|\gcd(U,-V)|$ such factors.
In Section~\ref{sec:reduction} we estimate the number of distinct elements $g$ of $U$ occurring in these factors.
Geroldinger, Grynkiewicz and Schmid \cite[proof of Theorem~5.1]{Ge-Gr-Sc11a} used subsequence sums to estimate the number of factors of length two.
For $C_4^3$, Geroldinger, Lin and Yang \cite[proof of Lemma~4.6]{Ge-Li-Ya26a} replaced a product of such pairs by $W(-W)$ with $W\in\A(G)$.
Combining this argument with the results on short zero-sum subsequences in Section~\ref{sec:prelim}, we settle the case $n\ge3m$.

For $n=2m$ the estimate in the proof of Proposition~\ref{prop:reduction} yields only $4\le\log_2(2m^2)$, which holds for every $m\ge3$.
If $n=2m$ and $p\in\{2,3\}$ divides $m$, we prove the assertion by considering zero-sum subsequences modulo $pG$.
Thus it remains to consider the case where $n=2m$ and $\gcd(m,6)=1$.
In Section~\ref{sec:proof} we study the projections of $U$ and $V$ modulo the unique subgroup of order two.
Let $h$ be the unique element of order two.
For all $P\mid U$ and $T\mid V$ with $|P|,|T|\le m$ and $\sigma(P)=\sigma(T)=h$, Proposition~\ref{prop:length} yields a lower bound for $\min\Lset(PT)$.
By Lemma~\ref{lem:weight} there are such $P$ and $T$ for which a weight estimate yields an upper bound for $\max\Lset(PT)$ strictly smaller than this lower bound, a contradiction.

\section{Background on zero-sum sequences}\label{sec:prelim}
\smallskip

For real numbers $a,b\in\mathbb R$, let $[a,b]=\{x\in\Z\colon a\le x\le b\}$ be the discrete interval between $a$ and $b$.
Let $G$ be an additive, finite abelian group.
The elements of the (multiplicative) free abelian monoid $\F(G)$ with basis $G$ are called \emph{sequences} over $G$, and $1$ denotes the trivial sequence.
If
\[
 S=g_1\cdot \ldots \cdot g_\ell=\prod_{g\in G}g^{\mathsf v_g(S)}\in\F(G)
\]
is a sequence over $G$, then $\mathsf v_g(S)$ is the \emph{multiplicity} of $g$ in $S$, $|S|=\ell=\sum_{g\in G}\mathsf v_g(S)$ is the \emph{length} of $S$, and $\supp(S)=\{g\in G\colon\mathsf v_g(S)>0\}$ is the \emph{support} of $S$.
Moreover,
\begin{itemize}[leftmargin=6mm,labelsep=1.5mm,itemsep=1pt,parsep=0pt,topsep=3pt]
\item $\sigma(S)=\sum_{i=1}^{\ell}g_i$ is the \emph{sum} of $S$,
\item $S_{G_1}=\prod_{g\in G_1}g^{\mathsf v_g(S)}$ is the subsequence of $S$ consisting of the terms in $G_1$, for $G_1\subseteq G$, and
\item $\Sigma(S)=\{\sum_{i\in I}g_i\colon\emptyset\ne I\subseteq[1,\ell]\}$ is the set of subsequence sums and $\Sigma^*(S)=\Sigma(S)\cup\{0\}$.
\end{itemize}
If $\varphi\colon G\to G_1$ is a map to a finite abelian group $G_1$, then we set $\varphi(S)=\varphi(g_1)\cdot \ldots \cdot\varphi(g_\ell)$.
In particular, $-S=(-g_1)\cdot \ldots \cdot(-g_\ell)$.
For $S,T\in\F(G)$, we denote by $\gcd(S,T)=\prod_{g\in G}g^{\min\{\mathsf v_g(S),\mathsf v_g(T)\}}$ the greatest common divisor of $S$ and $T$.
If $T\mid S$, then $T$ is called a \emph{subsequence} of $S$ and $ST^{-1}$ is the complementary subsequence.
Whenever positions in $S$ are prescribed, we distinguish the terms of $S$ by their indices.

The sequence $S$ is called \emph{zero-sum free} if $0\notin\Sigma(S)$ and a \emph{zero-sum sequence} if $\sigma(S)=0$.
Then $S\in\A(G)$ if and only if $S\in\B(G)\setminus\{1\}$ and every proper subsequence of $S$ is zero-sum free.
The maximal length of a zero-sum free sequence resp. of a minimal zero-sum sequence over $G$ is denoted by $\mathsf d(G)$ resp. $\D(G)$.
We have $\mathsf d(G)+1=\D(G)$, where $\D(G)$ is the \emph{Davenport constant} of $G$.
Indeed, $Ug^{-1}$ is zero-sum free for every $U\in\A(G)$ and every $g\mid U$, and $T\cdot(-\sigma(T))\in\A(G)$ for every zero-sum free sequence $T$.
For every integer $b\ge\exp(G)$, we denote by $\mathsf s_{\le b}(G)$ the smallest $\ell\in\N$ such that every sequence over $G$ of length at least $\ell$ has a nonempty zero-sum subsequence of length at most $b$.
In particular, $\eta(G)=\mathsf s_{\le\exp(G)}(G)$.

The following lemma records the values of $\D(G)$ and $\mathsf s_{\le b}(G)$ for groups of rank at most two.

\begin{lemma}\label{lem:known}
Let $G=C_m\oplus C_n$ with $1\le m\mid n$.
Then $\D(G)=m+n-1$, $\eta(G)=2m+n-2$ and $\mathsf s_{\le b}(G)=2\D(G)-b$ for every $b\in[n,\D(G)]$.
\end{lemma}
\begin{proof}
For $\D(G)$ and $\eta(G)$ we refer to \cite[Theorems~3.1 and~6.3]{Ga-Ge06a}.
If $b=\D(G)$, then $\mathsf s_{\le b}(G)=\D(G)$ by definition.
This also settles the case $m=1$.
For $m\ge2$ and $b\in[n,\D(G)-1]$, the assertion follows from the result of Wang and Zhao \cite{Wa-Zh17a} with $k=\D(G)-b\in[1,m-1]$ (see also \cite[Lemma~2.3(iv) of the preprint arXiv:2506.21383v2]{Zh-Ho26a}).
\end{proof}

\begin{lemma}\label{lem:tools}
Let $a\ge2$ be an integer and let $p$ be prime.
\begin{enumerate}
\item Every sequence of length $3a-2$ over $C_a^2$ has a zero-sum subsequence of length $a$ or $2a$.
\item Let $S\in\F(C_p^2)$ with $|S|\ge2p-1$ and $0\notin\supp(S)$.
If $|S_H|\le p-1$ for every subgroup $H$ of order $p$, then $\Sigma^*(S)=C_p^2$.
\item Let $S\in\F(C_a)$ be zero-sum free with $|S|=\ell>a/2$.
Then there is an element $e\in C_a$ of order $a$ such that $S=(c_1e)\cdot \ldots \cdot(c_\ell e)$ with $c_1,\ldots,c_\ell\in\N$ and $c_1+\ldots+c_\ell<a$.
\end{enumerate}
\end{lemma}
\begin{proof}
1. By \cite[Theorem~5.2]{Ge-Gr-Sc11b} with $d=a$, there is a nonempty zero-sum subsequence of length divisible by $a$.
Since $3a-2<3a$, the assertion follows.

2. Let $T\mid S$ with $|T|=2p-1$.
Since $0\notin\supp(T)$ and $|T_H|\le |S_H|\le p-1$ for every subgroup $H$ of order $p$, it follows from Peng \cite[Theorem~2]{Pe87a} that $C_p^2=\Sigma^*(T)\subseteq\Sigma^*(S)$.

3. See Savchev and Chen \cite[Theorem~8]{Sa-Ch07a}.
\end{proof}

In the next lemma we follow the argument in \cite[proof of Theorem~2, Part~1]{Fa-Ga-Wa-Zh-Zh12a}.

\begin{lemma}\label{lem:prescribed}
Let $S\in\B(C_a^2)$ with $a\ge2$ and $|S|\ge2a$.
Then $S$ has a nonempty zero-sum subsequence of length at most $a$.
If $|S|\ge2a+1$ and two positions are prescribed, such a subsequence can be required to contain both positions or neither.
\end{lemma}
\begin{proof}
If $|S|=2a$, then $|S|>\D(C_a^2)$ by Lemma~\ref{lem:known}, whence $S=S_1S_2$ with $S_1,S_2\in\B(C_a^2)\setminus\{1\}$.
Thus $\min\{|S_1|,|S_2|\}\le a$.

Suppose that $|S|\ge2a+1$, let $g_1,g_2$ be the terms at the two prescribed positions and let $R=S(g_1g_2)^{-1}$.
If $R$ has a nonempty zero-sum subsequence of length at most $a$, then the assertion follows.
So we may assume that $R$ has no such subsequence, whence $2a-1\le |R|\le3a-3$ by Lemma~\ref{lem:known}.
By Part~1 of Lemma~\ref{lem:tools}, the sequence $R'=R0^{3a-2-|R|}$ has a zero-sum subsequence $T$ of length $a$ or $2a$.
Since at most $a-1$ zeros were adjoined to $R$, in case $|T|=a$ we would obtain a nonempty zero-sum subsequence of $R$ of length at most $a$, a contradiction.
Thus $|T|=2a$ and $|R'T^{-1}|=a-2$.
Removing the adjoined zeros from $R'T^{-1}$ and adjoining $g_1g_2$, we obtain a zero-sum subsequence of $S$ of length at most $a$ containing both prescribed positions.
\end{proof}

\section{Reduction to the case where \texorpdfstring{$n=2m$ and $\gcd(m,6)=1$}{n = 2m and gcd(m,6) = 1}}\label{sec:reduction}

For the rest of the paper let $G=C_m\oplus C_n$ with $2\le m\mid n$ and $m<n$.
In order to prove Theorem~\ref{thm:main}, assume to the contrary that $\daleth(G)>n$.
Then there exist $U,V\in\A(G)$ and a factorization $W_1\cdot \ldots \cdot W_k$ of $UV$ such that
\begin{equation}\label{eq:k}
 UV=W_1\cdot \ldots \cdot W_k,\qquad k=\min(\Lset(UV)\setminus\{2\})>n .
\end{equation}
We first observe that $|U'|,|V'|\ge k$ for every factorization $U'V'$ of $UV$ of length two (cf.\ \cite[Lemma~5.1]{Ge-Gr-Sc11a}).
Indeed, matching the terms of $U'V'$ with those of $W_1\cdot \ldots \cdot W_k$ according to their multiplicities, we obtain $U'=X_1\cdot \ldots \cdot X_k$ and $V'=Y_1\cdot \ldots \cdot Y_k$, where $W_i=X_iY_i$ for all $i\in[1,k]$.
If $Y_i=1$ for some $i$, then $W_i\mid U'$, whence $W_i=U'$ and $V'=\prod_{j\ne i}W_j$, a contradiction to $V'\in\A(G)$ and $k-1\ge2$.
Similarly, $X_i\ne1$ for every $i\in[1,k]$.
Thus $|U'|=\sum_{i=1}^k|X_i|\ge k$ and $|V'|=\sum_{i=1}^k|Y_i|\ge k$.
In particular, $|U|,|V|\ge k>2$, whence $0\nmid UV$ and neither $U$ nor $V$ contains an \emph{opposite pair} $g(-g)$.

Let $S=\gcd(U,-V)$ and let $L$ be the subsequence of $U$ consisting of the terms of $U$ in the opposite pairs in \eqref{eq:k}.
Interchanging $U$ and $V$ replaces $S$ and $L$ by $-S$ and $-L$ and leaves $k$ unchanged.
Since $L\mid S$ and $|UV|\ge 2|L|+3(k-|L|)$, we obtain
\begin{equation}\label{eq:pairs}
 3k-|UV|\le |L|\le |S|.
\end{equation}

\begin{lemma}\label{lem:swap}
Let $1\ne X\mid U$ and $1\ne Y\mid V$ with $\sigma(X)=\sigma(Y)$.
If $|X|+|Y|<k$, then $UX^{-1}Y,VY^{-1}X\in\A(G)$.
Consequently, every zero-sum subsequence $R\mid U(-V)$ of length less than $k$ satisfies
\begin{equation}\label{eq:all}
 \mathsf v_g(R)\in\{0,\mathsf v_g(U)+\mathsf v_{-g}(V)\}\qquad(g\mid S).
\end{equation}
\end{lemma}
\begin{proof}
Since $|X|+|Y|<k\le\min\{|U|,|V|\}$, both $UX^{-1}$ and $VY^{-1}$ are zero-sum free.
Thus every factor in a factorization of $UX^{-1}Y$ contains a term of $Y$, whence $\max\Lset(UX^{-1}Y)\le |Y|$.
Similarly, $\max\Lset(VY^{-1}X)\le |X|$.
Since $(UX^{-1}Y)(VY^{-1}X)=UV$, the sum of the two maxima belongs to $\Lset(UV)$ and is at most $|X|+|Y|<k$.
By \eqref{eq:k} this sum is two, whence $UX^{-1}Y,VY^{-1}X\in\A(G)$.

For the second assertion, let $R\mid U(-V)$ with $\sigma(R)=0$ and $|R|<k$.
Assume to the contrary that $0<\mathsf v_g(R)<\mathsf v_g(U)+\mathsf v_{-g}(V)$ for some $g\mid S$.
Let $X=\gcd(R,U)$ and $-Y=RX^{-1}$, whence $Y\mid V$ and $|X|+|Y|=|R|<k$.
Then $g\mid X$ and $\sigma(Y)=\sigma(X)\ne0$, since $|X|\le |R|<k\le |U|$ and $U\in\A(G)$.
In particular, $Y\ne1$.
By the first assertion, $(UX^{-1}Y)(VY^{-1}X)$ is a factorization of $UV$ of length two, whence $|VY^{-1}X|\ge k>2$.
On the other hand, $\mathsf v_{-g}(Y)=\max\{0,\mathsf v_g(R)-\mathsf v_g(U)\}<\mathsf v_{-g}(V)$.
Hence $g(-g)$ is a proper zero-sum subsequence of $VY^{-1}X$, a contradiction.
\end{proof}

Lemma~\ref{lem:swap} holds for every factorization $U'V'$ of $UV$ of length two, with $S$ replaced by $\gcd(U',-V')$, since \eqref{eq:k} depends only on the product $UV$.

We next estimate the number of opposite pairs in a factorization of $U_1V_1$, where $U_1\mid U$, $V_1\mid V$, $\sigma(U_1)=\sigma(V_1)=h$ and $2h=0$.
For $U_1=U$ and $V_1=V$ we use the following lemma first with $\epsilon=1$ to prove that $n=2m$ and then with $\epsilon=0$ to estimate multiplicities in short zero-sum subsequences.
In Proposition~\ref{prop:length} we need the case $h\ne0$ and $\epsilon=1$.

\begin{lemma}\label{lem:count}
Let $U_1\mid U$ and $V_1\mid V$ with $\sigma(U_1)=\sigma(V_1)=h$ and $2h=0$.
After interchanging $(U,U_1)$ and $(V,V_1)$ if necessary, we may assume that $d=|U_1|\le c=|V_1|$.
Let $j\in\N$ and suppose that either $U_1V_1=UV$ and $j=k$, or $h\ne0$ and $\min\Lset(U_1V_1)\ge j$.
Let $S_1=\gcd(U_1,-V_1)$, $\epsilon\in\{0,1\}$ and
\[
 A=\prod_{g\in\supp(S_1)}g^{\mathsf v_g(U_1)-\epsilon},\qquad
 F=V_1(-A) \,.
\]
Let $t=0$ if $\epsilon=0$, and $t=1+\lfloor\log_2 |G|\rfloor$ if $\epsilon=1$ and $h=0$.
If $\epsilon=1$ and $h\ne0$, let $t$ be the maximum of $|\supp(B)|$ over all $B\mid S_1$ such that
\begin{equation}\label{eq:product}
 |B|\ge3j-d-c\qquad\text{and}\qquad
 \prod_{g\in\supp(B)}(1+\mathsf v_g(B))\le |G|.
\end{equation}
Then the following assertions hold.
\begin{enumerate}
\item The integer $t$ is well defined and $3j\le d+c+|A|+t$.
\item If $R\mid F$ satisfies $\sigma(R)=h$, $1\le |R|<c$ and $|R|<\max\{j,3j-d-|A|-t\}$, then $h=0$, $\epsilon=0$ and
\begin{equation}\label{eq:whole}
 \supp(R)\cap\supp(-S_1)\ne\emptyset,\qquad
 \mathsf v_x(R)\in\{0,\mathsf v_x(F)\}\quad(x\mid -S_1).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
1. Let $T$ be a nontrivial zero-sum subsequence of $U_1V_1$ and consider a factorization of $T$ of length $\min\Lset(T)$.
Let $B$ be the subsequence of $U_1$ consisting of the terms of $U_1$ in the opposite pairs of this factorization.
We first prove that $\sigma(T_1)\ne\sigma(T_2)$ whenever $T_1,T_2\mid B$ are distinct in $\F(G)$.
Assume to the contrary that $\sigma(T_1)=\sigma(T_2)$ and let $B_i=T_i\gcd(T_1,T_2)^{-1}$ for $i\in[1,2]$.
Then $1\ne B_1B_2\mid B$, $\supp(B_1)\cap\supp(B_2)=\emptyset$ and $\sigma(B_1)=\sigma(B_2)$.
Since $\sigma(B_1(-B_2))=0$, there is a $W\in\A(G)$ with $W\mid B_1(-B_2)$.
We have $0\nmid UV$, neither $B_1$ nor $B_2$ contains an opposite pair, and $\supp(B_1)\cap\supp(B_2)=\emptyset$.
Hence $|W|\ge3$.
Let $W=R_1(-R_2)$ with $R_1\mid B_1$ and $R_2\mid B_2$.
Then $W(-W)=(R_1R_2)(-R_1)(-R_2)$ is the product of the $|W|$ opposite pairs corresponding to $R_1R_2$.
Replacing these pairs by $W$ and $-W$, we obtain $\min\Lset(T)-|W|+2\in\Lset(T)$, a contradiction.
Thus $2^{|\supp(B)|}\le\prod_{g\in\supp(B)}(1+\mathsf v_g(B))=|\Sigma^*(B)|\le |G|$.

Suppose first that $h=0$, whence $U_1=U$, $V_1=V$ and $j=k$.
If $|L|<k$, let $B=L$, and if $|L|=k$, let $B=Lg^{-1}$ for some $g\mid L$.
In the latter case the pair $g(-g)$ is not involved in the replacement.
If $\sigma(T_1)=\sigma(T_2)$ for distinct $T_1,T_2\mid B$, then the construction of $W$ above yields $3\le |W|\le |B|<k$.
Replacing the corresponding $|W|$ pairs by $W$ and $-W$, we would obtain $k-|W|+2\in\Lset(UV)\cap[3,k-1]$, a contradiction to \eqref{eq:k}.
Thus $2^{|\supp(B)|}\le |G|$, whence $|\supp(L)|\le|\supp(B)|+1\le1+\lfloor\log_2|G|\rfloor$.

If $h\ne0$, consider a factorization of $U_1V_1$ of minimum length.
Since this length is at least $j$ and each factor other than an opposite pair has length at least three, there are at least $3j-d-c$ opposite pairs.
Thus the corresponding sequence $B$ satisfies \eqref{eq:product}, and $t$ is well defined.

For $h=0$ the number of opposite pairs in \eqref{eq:k} is at least $3j-d-c$ by \eqref{eq:pairs}.
In either case each $g\mid S_1$ contributes at most $\mathsf v_g(A)+\epsilon$ such pairs, and for $\epsilon=1$ at most $t$ distinct elements of $U_1$ occur in the pairs.
Thus $3j-d-c\le |A|+t$.

2. Let $X=\gcd(R,V_1)$ and $-Y=RX^{-1}$.
If $R\mid V_1$, then $\sigma(V_1R^{-1})=h-h=0$ and $1\le |V_1R^{-1}|<|V_1|\le|V|$, a contradiction to $V\in\A(G)$.
Thus $1\ne Y\mid A$.
For each $g\mid Y$ we have $\mathsf v_{-g}(X)=\mathsf v_{-g}(V_1)>0$.
In particular $X$ is nonempty and proper in $V_1$.
The sequences
\[
 Z=(V_1X^{-1})Y,\qquad Z'=(U_1Y^{-1})X
\]
are nonempty zero-sum sequences, since $\sigma(X)-\sigma(Y)=h=-h$.
If $Y=U_1$, then $\sigma(X)=0$, a contradiction to $1\ne X\mid V$ and $|X|<|V|$.
Thus $V_1X^{-1}$ and $U_1Y^{-1}$ are zero-sum free, whence every factor of $Z$ contains a term of $Y$ and every factor of $Z'$ a term of $X$.

We now prove that $\min\Lset(Z)+\min\Lset(Z')<j$.
Assume to the contrary that $j\le\min\Lset(Z)+\min\Lset(Z')\le|Y|+|X|=|R|$.
Let $\ell=\min\Lset(Z)$ and consider factorizations of $Z$ and $Z'$ of minimum length.
Since $-g\nmid V_1X^{-1}$ for every $g\mid Y$ and neither $U$ nor $V$ contains an opposite pair, $Z$ contains no opposite pair.
Thus $|Z|\ge3\ell$.
Every opposite pair in the factorization of $Z'$ contains one term of $U_1Y^{-1}$ and one of $X$.
Let $B$ consist of the terms of $U_1Y^{-1}$ in these pairs.
Then $B\mid\gcd(U_1Y^{-1},-X)\mid S_1$ and
\[
 |B|\ge3(j-\ell)-|Z'|\ge3j-|Z|-|Z'|=3j-d-c .
\]
By the argument in Part~1 for a factorization of $T=Z'$ of minimum length we have $2^{|\supp(B)|}\le\prod_{g\in\supp(B)}(1+\mathsf v_g(B))\le |G|$.
Thus $B$ satisfies \eqref{eq:product}.
If $\epsilon=1$, then $|\supp(B)|\le t$ by the definition of $t$ for $h\ne0$ and by $|\supp(B)|\le\lfloor\log_2|G|\rfloor$ for $h=0$.
Since $Y\mid A$ and $\mathsf v_g(U_1Y^{-1})=\mathsf v_g(AY^{-1})+\epsilon$ for every $g\mid B$, we obtain
\[
 |B|\le |A|-|Y|+\epsilon|\supp(B)|\le |A|-|Y|+t .
\]
Now $\ell\le |Y|$ and $|Z'|=d-|Y|+|X|$ imply that
\[
 3j\le3\ell+|Z'|+|B|\le3|Y|+d-|Y|+|X|+|A|-|Y|+t=d+|R|+|A|+t .
\]
Thus $|R|\ge\max\{j,3j-d-|A|-t\}$, a contradiction.

If $h\ne0$, then $j\le\min\Lset(U_1V_1)\le\min\Lset(Z)+\min\Lset(Z')$, a contradiction.
Hence $h=0$ and $j=k$.
Since $ZZ'=UV$ and $\min\Lset(Z)+\min\Lset(Z')<k$, it follows from \eqref{eq:k} that $Z,Z'\in\A(G)$.
Since $1\ne Y\mid A$ and $-Y\mid R$, we have $\supp(R)\cap\supp(-S_1)\ne\emptyset$.
Let $g\mid S_1$ with $-g\mid R$.
Then $-g\mid X$, since $-g\mid V_1$.
If $g\mid U_1Y^{-1}$, then $g(-g)\mid Z'$ and $|Z'|\ge k>2$, a contradiction to $Z'\in\A(G)$.
Thus $\mathsf v_g(Y)=\mathsf v_g(U_1)$ and, since $g\mid Y$, we have $\mathsf v_{-g}(X)=\mathsf v_{-g}(V_1)$.
Since $Y\mid A$, it follows that $\mathsf v_g(U_1)\le\mathsf v_g(A)$, whence $\epsilon=0$.
Consequently $\mathsf v_{-g}(R)=\mathsf v_{-g}(V_1)+\mathsf v_g(A)=\mathsf v_{-g}(F)$ for every $g\mid S_1$ with $-g\mid R$, proving \eqref{eq:whole}.
\end{proof}

\begin{proposition}\label{prop:reduction}
We have $n=2m$.
For $|U|\le|V|$, let $A,F$ be as in Lemma~\ref{lem:count} with $U_1=U,V_1=V$ and $\epsilon=0$.
There is an integer $b$ with $2m\le b<|V|$ such that
\begin{equation}\label{eq:size}
 |F|+b\ge6m+2
\end{equation}
and every nonempty zero-sum subsequence $R\mid F$ of length at most $b$ satisfies \eqref{eq:whole} with $S_1=S$.
\end{proposition}
\begin{proof}
We may assume that $|U|\le|V|$.
For either value of $\epsilon$ in Lemma~\ref{lem:count} with $U_1=U,V_1=V$, let
\[
 b=\max\{k,3k-|U|-|A|-t\}-1.
\]
Since $n<k\le |V|$ and $3k-|U|-|A|-t\le |V|$ by Part~1 of Lemma~\ref{lem:count}, we have $n\le b<|V|$.
Moreover, $|F|=|V|+|A|$, whence $|F|+b\ge3k+|V|-|U|-t-1$.
If $\epsilon=1$, it follows from Part~2 of Lemma~\ref{lem:count} that $F$ has no nonempty zero-sum subsequence of length at most $b$.
Thus $|F|<\mathsf s_{\le b}(G)$, whence $3k-t-1\le |F|+b\le2\D(G)-1$ by Lemma~\ref{lem:known}.
Since $k\ge n+1$ and $t=1+\lfloor\log_2(mn)\rfloor$, we obtain
\[
 n-2m+4\le\log_2(mn).
\]
If $n\ge3m$, then $2^{n-2m+4}/(mn)\ge2^{m+4}/(3m^2)>1$, a contradiction.
Indeed, $2^n/n$ increases for $n\ge2$, and $2^{m+4}>3m^2$ holds for $m=2,3$ and hence for all $m\ge2$, since $2m^2>(m+1)^2$ for $m\ge3$.
Thus $n=2m$.
For $\epsilon=0$ we have $t=0$, whence $|F|+b\ge3k-1\ge6m+2$, and Part~2 of Lemma~\ref{lem:count} yields \eqref{eq:whole}.
\end{proof}

By Proposition~\ref{prop:reduction}, we have $n=2m$.
We next show that neither $2$ nor $3$ divides $m$.
After interchanging $U$ and $V$ if necessary, we may assume that $|U|\le |V|$.
Let $F$ and $b$ be as in Proposition~\ref{prop:reduction}.
For the proof of Proposition~\ref{prop:small} we call a term of $F$ \emph{marked} if it belongs to $\supp(-S)$.
Every marked term has multiplicity at least two in $F$.
By \eqref{eq:whole}, every nonempty zero-sum subsequence $R\mid F$ of length at most $b$ contains a marked term and satisfies
\begin{equation}\label{eq:mark}
 \mathsf v_x(R)\in\{0,\mathsf v_x(F)\}\quad\text{for all marked terms }x .
\end{equation}

\begin{proposition}\label{prop:small}
We have $\gcd(m,6)=1$.
\end{proposition}
\begin{proof}
Suppose that $p\in\{2,3\}$ divides $m$ and let $H=pG$.
Then $H\cong C_{m/p}\oplus C_{2m/p}$ and $G/H\cong C_p^2$.
We first show that it suffices to find disjoint nonempty subsequences $B_1,\ldots,B_l$ of $F$ with $\sigma(B_i)\in H$ for all $i\in[1,l]$ and with the following properties.
The sequences $B_i$, called \emph{blocks}, have length at most $p$, with the possible exception of one block of length four in case $p=3$ and $3\nmid b$.
If a product $R=\prod_{i\in I}B_i$, with $I\subseteq[1,l]$, satisfies \eqref{eq:mark}, then $R$ contains no marked term.
Let $\delta=1$ if there is a block of length four and $\delta=0$ otherwise.
We require in addition that
\begin{equation}\label{eq:blocks}
 pl+b-\delta\ge 2p\D(H).
\end{equation}
Indeed, since $2m\le b\le3m-2$ and $\delta=1$ only if $p=3$ and $3\nmid b$, we have $2m/p\le\lfloor(b-\delta)/p\rfloor\le\D(H)=3m/p-1$.
By \eqref{eq:blocks}, $l+\lfloor(b-\delta)/p\rfloor\ge2\D(H)$.
Thus $\sigma(B_1)\cdot \ldots \cdot\sigma(B_l)$ has a nonempty zero-sum subsequence of length at most $\lfloor(b-\delta)/p\rfloor$ by Lemma~\ref{lem:known}.
Thus for some $\emptyset\ne I\subseteq[1,l]$ the sequence $R=\prod_{i\in I}B_i$ has sum zero and length at most $p|I|+\delta\le b$.
By \eqref{eq:whole}, $R$ satisfies \eqref{eq:mark} and contains a marked term, a contradiction.

For both $p=2$ and $p=3$, we omit one $x$ for every marked $x\mid F_H$ and let each of the remaining terms of $F_H$ form a block.
Since $\mathsf v_x(F_H)\ge2$ for every such $x$, we obtain at least $|F_H|/2$ blocks.
In what follows, we consider any product $R$ of the final blocks such that $R$ satisfies \eqref{eq:mark}.
If one position of a marked term $x$ does not belong to $R$, then $\mathsf v_x(R)<\mathsf v_x(F)$, whence $x\nmid R$.
In particular, no position of a block containing such an $x$ belongs to $R$.

\smallskip
\noindent\textbf{Case 1.} $p=2$.\quad In each of the three nonzero cosets of $H$ we form pairs.
Suppose first that the coset contains marked terms and let $x_1,\ldots,x_s$ be the distinct marked terms in this coset.
Since $\mathsf v_{x_i}(F)\ge2$ for every $i\in[1,s]$, we can omit one $x_1$ and form the pairs $x_ix_{i+1}$ for all $i\in[1,s-1]$.
Then $x_1\nmid R$ and, if $x_i\nmid R$ for some $i<s$, the pair $x_ix_{i+1}$ does not occur in $R$, whence $x_{i+1}\nmid R$ by \eqref{eq:mark}.
Thus $x_i\nmid R$ for all $i\in[1,s]$.
In each coset we partition the remaining terms into pairs apart from at most one term.
Hence $2l\ge |F|-6$ and, by \eqref{eq:size}, $2l+b\ge6m-4=4\D(H)$.

\smallskip
\noindent\textbf{Case 2.} $p=3$.\quad For every nonzero $x\in G/H$, let $F_x$ be the subsequence of $F$ in the coset $x$.
Let $r_x\equiv |F_x|\pmod3$, where $r_x\in[0,2]$ if $F_x$ has no marked term and $r_x\in[1,3]$ otherwise.
We first partition $F_x$ into triples apart from $r_x$ positions.
Every such triple has sum in $H$.
We retain the $r_x$ positions for the construction of further blocks.
Whenever we omit a position, we use it in none of the blocks, so it does not belong to $R$.
In one case with $r_x=1$ we shall retain $r_x+3=4$ positions instead of one.

Suppose that $F_x$ contains a marked term.
We show that among the $r_x$ positions we can retain at least $\min\{2,r_x\}$ marked positions such that, if one of them does not belong to $R$, then no marked position of $F_x$ belongs to $R$.

Initially we group the marked positions according to their values.
Every group has at least two positions, since every marked term has multiplicity at least two.
By \eqref{eq:mark}, all positions of any one group belong to $R$ or none of them do.
We call a position available if it has not yet been used in a block.
Suppose that more than four positions of $F_x$ are still available and that there are at least two groups.
If one group has at least three available positions, we form a triple with two of them and one from another group.
Otherwise each group has two available positions.
Then we form a triple with one position from each of three groups or, if there are only two groups, one from each and an unmarked position.
Since $R$ is a product of blocks, either all three positions of the new block belong to $R$ or none of them do.
Thus we can join the groups involved into one group, since the same alternative holds for all their marked positions, including those in earlier blocks.
The new group has at least $3+2-3=2$ available positions in the first case, $6-3=3$ in the second and $4-2=2$ in the third.

We proceed in this way until only one group or at most four positions remain.
If there is only one group, we retain as many of its available positions as possible among the $r_x$ positions and form triples with the other terms.
Otherwise there are four positions in two groups of two, whence $r_x=1$.
Any triple joins these two groups, and we retain the fourth position.
This proves the assertion.

If $r_x=1$ and we need four positions, we stop when four positions remain.
Indeed, the number of available positions is congruent to one modulo three and thus is at least seven as long as it exceeds four.
If only one group remains when at least four positions are available, we retain four positions including a marked one and partition the others into triples.
If there are still two groups when four positions remain, we shall omit one position of each group.

We next consider the four pairs of nonzero cosets $\{x,-x\}$ of $H$.
Since the terms of $F_x$ and $F_{-x}$ have opposite images in $G/H$, any pair with one term from each coset has sum in $H$.
After interchanging $x$ and $-x$ if necessary, let $r=r_x\ge s=r_{-x}$.
We form the following pairs from the retained positions.
For each $\{x,-x\}$ we first show that if none of the positions retained after pairing belongs to $R$, then no marked position of $F_xF_{-x}$ belongs to $R$.
\begin{itemize}[leftmargin=6mm,itemsep=1pt,parsep=0pt,topsep=3pt]
\item If $s=0$ or $r=s=1$, we form no pair.
\item If $r=s=3$, we omit a marked term from each coset and form two pairs.
\item For $(r,s)\in\{(3,1),(3,2),(2,2),(2,1)\}$ we form one pair, except when $(r,s)=(2,1)$ and only $F_{-x}$ contains marked terms.
If there is a marked term, then in at least one of the two cosets there are two retained marked positions.
Indeed, the only exception would be $(2,1)$ with marked terms in $F_{-x}$ only.
In a coset with two retained marked positions we use one in the pair and retain the other.
Since the latter position does not belong to $R$ by assumption, neither position of the pair belongs to $R$.
This also excludes the only retained position of $F_{-x}$ when $s=1$.
If neither coset contains marked terms, any pair suffices.
\end{itemize}
Suppose now that $(r,s)=(2,1)$ and only $F_{-x}$ contains marked terms.
Since $|F_{-x}|\equiv1\pmod3$ and every marked term has multiplicity at least two, we have $|F_{-x}|\ge4$.
In this case we retain $r_{-x}+3=4$ positions in $F_{-x}$ instead of one.
We omit two of them, including a marked position, and use the other two to form two pairs with the two terms of $F_x$ retained for this purpose.
If the four positions are in two groups, we omit one position of each group.
Thus no marked position of $F_{-x}$ belongs to $R$.

For each $\{x,-x\}$ let $d_x$ be $|F_x|+|F_{-x}|$ minus three times the number of blocks formed in the two cosets.
If we form $i$ pairs, then $d_x=r+s-3i$, except when we retain four positions in $F_{-x}$, in which case $d_x=2+4-3\cdot2=0$.
Thus in all cases
\[
 d_x=\begin{cases}
  0 & \text{if } (r,s)\in\{(0,0),(2,1),(3,3)\},\\
  1 & \text{if } (r,s)\in\{(1,0),(2,2),(3,1)\},\\
  2 & \text{if } (r,s)\in\{(1,1),(2,0),(3,2)\},\\
  3 & \text{if } (r,s)=(3,0).
 \end{cases}
\]
If $d_x=3$, then at least two of the three retained positions of $F_x$ are marked.
Hence we can use two positions and still omit a marked position.
If $d_x=2$, then $(r,s)\in\{(2,0),(1,1),(3,2)\}$.
In the first case we can use one position and still omit a marked position if there is one.
In the other two cases each coset has a retained position.
For $d_x=1$ at least one position is retained.

Let $d$ be the sum of the four integers $d_x$.
Since we have at least $|F_H|/2$ blocks in $F_H$, the number $l$ of blocks constructed so far satisfies
\[
 |F|-3l\le |F_H|-3|F_H|/2+d\le d\le12 \,.
\]
If $d\le8$, we omit all positions retained after pairing.
Then $\delta=0$ and $3l+b\ge |F|+b-8\ge6m-6=6\D(H)$ by \eqref{eq:size}, as required.
Thus we may assume that $d\ge9$, whence at least three of the four integers $d_x$ are positive.
For each pair with $d_x>0$ we take as representative a coset in which there is a retained position.
In forming further blocks we use only such positions.

Suppose first that all four integers are positive.
Any four representatives of the four pairs $\{x,-x\}$ in $C_3^2$ contain three with sum zero.
Indeed, for two of them $u,v$, the others belong to $\{\pm(u+v)\}$ and $\{\pm(u-v)\}$ after relabeling.
If the third representative is $-u-v$, the assertion follows.
Otherwise $(u+v)+(u-v)=-u$ and $(u+v)+(v-u)=-v$.
If $d=12$, then all four integers $d_x$ equal three.
We form two triples on the same three representatives and omit a marked position in each of the three cosets.
Thus no marked position of any of these cosets belongs to $R$.

For $9\le d\le11$ one further triple suffices.
If at least two of the integers $d_x$ equal three, then every zero-sum triple of representatives contains an $x$ with $d_x=3$.
We use a marked position of $F_x$ in the triple and omit another marked position of $F_x$.
Since both positions are in the same group, the triple cannot belong to $R$.
Thus the positions used in the other two cosets do not belong to $R$ either, as required in the construction of the pairs.

If only one of the integers equals three, then the others equal two.
If all three correspond to $(2,0)$, we can use any zero-sum triple, omitting a marked position in each coset containing marked terms.
Otherwise both signs are available for at least one of the three representatives with $d_x=2$, since $(r,s)=(1,1)$ or $(3,2)$ for this pair.
Changing the sign of this representative if necessary, we may assume that the three representatives with $d_x=2$ do not sum to zero.
Thus every zero-sum triple of representatives contains the representative $x$ with $d_x=3$, and we proceed as above.

Finally, if precisely three integers $d_x$ are positive, then all three equal three.
Let $u,v,w$ be the corresponding representatives.
Since $u,v$ form a basis of $C_3^2$ and $w\notin\langle u\rangle\cup\langle v\rangle$, we have $w=\pm u\pm v$.
After relabeling, $u+v+w=0$ or $-u+v+w=0$.
In the first case we form a triple, and in the second case with $3\nmid b$ we form a block of length four since $2u+v+w=0$.
In both constructions we use at most two positions of any one coset and omit a marked position in each of the three cosets.
If $-u+v+w=0$ and $3\mid b$, we form no further block.

We omit all positions not used in the construction and let $l$ now denote the total number of blocks.
By construction, no marked position belongs to $R$.
Each additional block decreases $|F|-3l$ by three.
Thus $|F|-3l\le6$ if $\delta=1$ and $|F|-3l\le8$ if $\delta=0$, apart from the case where $|F|-3l=9$ and $3\mid b$.
Since $|F|+b\ge6m+2=6\D(H)+8$, we obtain \eqref{eq:blocks} in the first two cases.
In the exceptional case $3l+b\ge6\D(H)-1$ and $3\mid (3l+b)$, whence $3l+b\ge6\D(H)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

By Propositions~\ref{prop:reduction} and~\ref{prop:small}, we have $n=2m$ and $\gcd(m,6)=1$.
Thus $G[2]=\{g\in G\colon 2g=0\}=\{0,h\}$ for some $h\ne0$.
Let $\varphi\colon G\to G/G[2]\cong C_m^2$ be the natural homomorphism, and let $\bar g=\varphi(g)$ and $\bar W=\varphi(W)$ for $g\in G$ and $W\in\F(G)$.
We set
\[
 E=\{g\in G\colon g(-g)\mid UV\}=\supp(S)\cup\supp(-S).
\]
A position of $UV$ is called \emph{marked} if its element belongs to $E$.
By \eqref{eq:pairs}, $|S|\ge3k-2\D(G)\ge5$.
In particular, both $U$ and $V$ have at least five marked positions.

\begin{lemma}\label{lem:joint}
Let $W\in\{U,V\}$.
\begin{enumerate}
\item There is a nonempty $P\mid W$ with $|P|\le m$ and $\sigma(\bar P)=0$.
For every such $P$, we have $\sigma(P)=h$, $\bar P,\overline{WP^{-1}}\in\A(C_m^2)$ and $\supp(P)\cap E=\emptyset$.
\item If $X\mid W$ and $\sigma(\bar X)=0$, then $X_E=1$ or $X_E=W_E$.
\end{enumerate}
\end{lemma}
\begin{proof}
1. Since $\bar W\in\B(C_m^2)$ and $|\bar W|=|W|\ge k\ge2m+1$, it follows from Lemma~\ref{lem:prescribed} that there is a nonempty $P\mid W$ with $|P|\le m$ and $\sigma(\bar P)=0$.
Let $P$ be any such subsequence.
Since $W\in\A(G)$, every nonempty proper subsequence of $W$ with sum in $G[2]$ has sum $h$.
No two such subsequences divide one another properly, since otherwise their quotient would be a nonempty proper zero-sum subsequence of $W$.
Hence $\sigma(P)=h$ and $\bar P,\overline{WP^{-1}}\in\A(C_m^2)$.

We next prove that $\supp(P)\cap E=\emptyset$.
Let $1\ne P\mid U$ and $1\ne T\mid V$ with $|P|,|T|\le m$ and $\sigma(\bar P)=\sigma(\bar T)=0$.
Since $\sigma(P)=\sigma(T)=h$ and $|P|+|T|\le2m<k$, it follows from \eqref{eq:all} applied to $P(-T)$ that, for every $g\mid S$, either $PT$ contains all positions of $g$ in $U$ and of $-g$ in $V$, or it contains none of them.
For each $g\mid S$, the positions of $-g$ in $T$ determine which alternative holds for every such $P$, and the positions of $g$ in $P$ determine the alternative for every such $T$.
Thus the alternative depends only on $g$.
If the alternatives differed for two distinct elements of $S$, we could prescribe one position of each in $U$.
Then every such $P$ would contain precisely one of the two positions, a contradiction to Lemma~\ref{lem:prescribed} applied to $\bar U$, since $|U|\ge2m+1$.

Assume to the contrary that $PT$ contains all marked positions.
Let $F=V(-A)$ and $b$ be as in Proposition~\ref{prop:reduction}, where $|U|\le |V|$.
For $g\mid S$ let $Q=FT^{-1}(-g)^{-1}$, where the position of $-g$ is from $-A$.
Then $a=\min\{2m-1,b-|T|\}\ge m$ and
\[
 |Q|+a=\min\{|F|-|T|+2m-2,\,|F|+b-2|T|-1\}\ge4m+1,
\]
where we used $|T|\le m$, $|F|+b\ge6m+2$ and $|F|\ge6m+2-b\ge3m+4$.
Since $a\in[m,2m-1]$ and $|Q|\ge4m+1-a\ge\mathsf s_{\le a}(C_m^2)$ by Lemma~\ref{lem:known}, there is a nonempty $R\mid Q$ with $|R|\le a$ and $\sigma(\bar R)=0$.
If $\sigma(R)=0$, then by \eqref{eq:whole} we have $\mathsf v_{-x}(R)=\mathsf v_{-x}(F)$ for some $x\mid S$, a contradiction to $RT\mid F$ and $-x\mid T$.
Thus $\sigma(R)=h$.
Now $RT$ is a zero-sum subsequence of $F$ of length at most $a+|T|\le b$.
Since $-g\mid T$ and $RT\mid F(-g)^{-1}$, we have $0<\mathsf v_{-g}(RT)<\mathsf v_{-g}(F)$, a contradiction to \eqref{eq:whole}.

2. By symmetry it suffices to consider $W=V$.
Let $P\mid U$ and $T\mid V$ be as in Part~1, and let $U_1=UP^{-1}$ and $V_1=VT^{-1}$.
Since $\sigma(P)=\sigma(T)=h$ and $|P|+|T|<k$, it follows from Lemma~\ref{lem:swap} that $U_1T,PV_1\in\A(G)$.
Assume to the contrary that $V$ has a subsequence with sum in $G[2]$ containing some but not all marked positions.
Let $XY$ be such a subsequence with $X\mid T$ and $Y\mid V_1$.
Since $T_E=1$ by Part~1, both $Y$ and $V_1Y^{-1}$ contain a marked position.
Moreover, $XY$ is a nonempty proper subsequence of $V$, whence $\sigma(XY)=h$.
Thus $\sigma(TX^{-1})=\sigma(Y)$ and $\sigma(X)=\sigma(V_1Y^{-1})$.
The zero-sum sequences
\[
 (TX^{-1})(-Y)\quad\text{and}\quad X\big(-(V_1Y^{-1})\big)
\]
divide $T(-V_1)$ and their lengths sum to $|V|\le3m-1<2k$.
Let $R$ be one of these sequences with $|R|<k$.
Since $P_E=1$ and $R$ contains the negative of a marked term of $V_1$, there is a $g\mid\gcd(U_1,-V_1)$ with $g\mid R$.
Thus $g\mid\gcd(U_1T,-(PV_1))$ and
\[
 0<\mathsf v_g(R)\le\mathsf v_g(T)+\mathsf v_{-g}(V_1)
 <\mathsf v_g(U_1T)+\mathsf v_{-g}(PV_1) \,,
\]
a contradiction to \eqref{eq:all} for the factorization $(U_1T)(PV_1)$ of $UV$.
\end{proof}

\begin{proposition}\label{prop:length}
Let $P\mid U$ and $T\mid V$ be as in Part~1 of Lemma~\ref{lem:joint} and let $f\in\Lset(PT)$.
Then
\begin{equation}\label{eq:f}
 2m+5-\log_2(2m^2)\le3f\le |P|+|T|\le2m .
\end{equation}
If $m\ge25$, then $\min\{|U|,|V|\}\ge5m/2$.
\end{proposition}
\begin{proof}
After interchanging $(U,P)$ and $(V,T)$ if necessary, we may assume that $|UP^{-1}|\le |VT^{-1}|$.
Let $j=k-f$, $U_1=UP^{-1}$, $V_1=VT^{-1}$, $d=|U_1|$ and $c=|V_1|$.
By Lemma~\ref{lem:joint}, $\sigma(U_1)=\sigma(V_1)=h$ and $PT$ contains no opposite pair.
Hence $3f\le |P|+|T|\le2m$, whence $j>m$.

We first prove that $\min\Lset(U_1V_1)\ge j$.
Otherwise $f+\min\Lset(U_1V_1)\in\Lset(UV)$ and $f+\min\Lset(U_1V_1)<k$.
By \eqref{eq:k} we have $f=\min\Lset(U_1V_1)=1$, whence $PT$ is a factor in a factorization of $UV$ of length two, a contradiction to $|PT|<k$.
Since $U_1$ and $V_1$ are zero-sum free, each factor of $U_1V_1$ contains a term of $U_1$ and a term of $V_1$.
Thus $m<j\le d\le c\le2m-1$, where the last inequality follows from $\bar V_1\in\A(C_m^2)$.

Let $A,F,t$ be as in Lemma~\ref{lem:count} with $\epsilon=1$.
Since $3j\le d+c+|A|+t$, we have $m\le b<c$ for $b=\max\{j,3j-d-|A|-t\}-1$.
We assert that $\bar F$ has no nonempty zero-sum subsequence of length at most $b$.
Assume to the contrary that $1\ne R\mid F$ with $|R|\le b$ and $\sigma(\bar R)=0$.
Since $|R|\le b<c$ and $h\ne0$, Part~2 of Lemma~\ref{lem:count} implies that $\sigma(R)\ne h$.
Thus $\sigma(R)=0$.
Since $V_1$ is zero-sum free, we have $-g\mid R$ for some $g\mid A$.
Then $0<\mathsf v_{-g}(R)\le\mathsf v_{-g}(F)=\mathsf v_{-g}(V_1)+\mathsf v_g(U_1)-1$.
In view of $R\mid V(-U)$ and $|R|<c<k$, this is a contradiction to \eqref{eq:all} with $U$ and $V$ interchanged.
Since $|F|=c+|A|$ and $|\bar F|<\mathsf s_{\le b}(C_m^2)$, the definition of $b$ and Lemma~\ref{lem:known} imply that
\[
 3j+c-d-t-1\le |F|+b\le4m-3 .
\]
Since $t\le\log_2(2m^2)$ by \eqref{eq:product} and $k\ge2m+1$, we obtain $3f=3k-3j\ge 2m+5+c-d-t$, proving \eqref{eq:f}.
Let $u=\min\{|U|,|V|\}$ and $v=\max\{|U|,|V|\}$.
Since $\big||P|-|T|\big|\le2m-|P|-|T|$ and $3f\le|P|+|T|$, we obtain
\begin{equation}\label{eq:diff}
 v-u\le c-d+2m-|P|-|T|\le 6m-2+t-3k\le t-5 .
\end{equation}

We next show that every $g\mid S_1=\gcd(U_1,-V_1)$ satisfies $2\mathsf v_g(S_1)\le m-1$.
Otherwise $X=g^{(m+1)/2}\mid U_1$ and $Y=(-g)^{(m-1)/2}\mid V_1$.
If $mg=0$, then $g^m\mid U(-V)$ and $\mathsf v_g(U)+\mathsf v_{-g}(V)\ge m+1$, a contradiction to \eqref{eq:all}.
Since $mg\in G[2]$, we have $mg=h$, whence $\sigma((U_1X^{-1})Y)=\sigma((V_1Y^{-1})X)=0$.
Every factor of $(U_1X^{-1})Y$ contains a term of $Y$ and every factor of $(V_1Y^{-1})X$ a term of $X$.
Thus $j\le\min\Lset(U_1V_1)\le |X|+|Y|=m$, a contradiction.

Suppose now that $m\ge25$ and $u<5m/2$.
Let $B$ attain the maximum $t$ in Lemma~\ref{lem:count}.
Since $3f\le |P|+|T|$ and $2u\le5m-1$, it follows from \eqref{eq:product} and \eqref{eq:diff} that
\[
 |B|\ge3j-d-c\ge3k-u-v\ge m+4-(v-u),\qquad t\ge5+v-u .
\]
By the concavity of $\log_2(1+x)$ for $1\le x\le (m-1)/2$, we have
\[
 \log_2(1+x)\ge 1+\lambda(x-1),\qquad
 \lambda=\frac{2}{m-3}\log_2\frac{m+1}{4}\le\frac12 .
\]
The last inequality holds for $m\ge25$ since $(m-3)/4-\log_2((m+1)/4)$ is positive at $25$ and increasing thereafter.
Summing over the multiplicities in $B$, we obtain
\[
 \log_2(2m^2)\ge (1-\lambda)t+\lambda|B|
 \ge 5+\lambda(m-1)+(1-2\lambda)(v-u)
 \ge 5+2\log_2\frac{m+1}{4}=\log_2(2(m+1)^2),
\]
a contradiction.
\end{proof}

We next estimate $\max\Lset(PT)$ for a suitable choice of the subsequences $P$ and $T$ in Proposition~\ref{prop:length}.
Let $p$ be a prime divisor of $m$ and let $m=ap$.
Then $p\ge5$ and either $a=1$ or $a\ge5$.
Let $K=aG\cong C_p\oplus C_{2p}$ and let $\pi\colon G\to G/K\cong C_a^2$ be the natural homomorphism.
We have $G[2]\subseteq K$ and $\varphi(K)\cong C_p^2$.

\begin{lemma}\label{lem:cover}
Let $m=ap$, where $p\ge5$ is prime, $a\ge1$, $\gcd(a,6)=1$ and $G=C_m\oplus C_{2m}$.
If $R$ is a zero-sum free sequence over $G$ of length at least $3m-2a-6$, then $\Sigma^*(R)+aG=G$.
\end{lemma}
\begin{proof}
We proceed by induction on $a$, the assertion being clear for $a=1$.
Let $a>1$, let $r$ be a prime divisor of $a$ and let $\psi\colon G\to G/rG\cong C_r^2$ be the natural homomorphism.
We first prove that there is a subsequence $X\mid R$ with $|X|\le2r-1$ and $\Sigma^*(\psi(X))=G/rG$.

Let $H$ be a subgroup of $G/rG$ of order $r$.
The subgroup $\psi^{-1}(H)$ of $G$ has rank at most two, order $2m^2/r$ and exponent dividing $2m$.
If $\exp(\psi^{-1}(H))=2m$, then $\psi^{-1}(H)\cong C_{m/r}\oplus C_{2m}$.
Otherwise $\exp(\psi^{-1}(H))\le m$ and $\D(\psi^{-1}(H))\le2m-1$ by Lemma~\ref{lem:known}.
Thus in both cases $\D(\psi^{-1}(H))\le2m+m/r-1$.
Since $R$ is zero-sum free and $m\ge5a$, we have
\[
 |R|-|R_{\psi^{-1}(H)}|\ge m-m/r-2a-4\ge2a-4\ge r-1 .
\]
Moreover, $|R_{rG}|\le3m/r-2$, whence $\psi(R)$ has at least $3m-3m/r-2a-4\ge2r-1$ nonzero terms.
Suppose first that some subgroup $H$ of order $r$ contains at least $r-1$ nonzero terms of $\psi(R)$.
Let $X\mid R$ be such that $\psi(X)$ consists of $r-1$ such terms and $r-1$ terms in $(G/rG)\setminus H$.
In $C_r$ the addition of a nonzero term increases the number of subsequence sums, including $0$, until the whole group is obtained, since no proper nonempty subset is invariant under translation by this term.
Thus the first $r-1$ terms represent all elements of $H$ and the others represent all cosets of $H$, whence $\Sigma^*(\psi(X))=G/rG$.
If there is no such subgroup, then any $2r-1$ nonzero terms of $\psi(R)$ suffice by Part~2 of Lemma~\ref{lem:tools}.

Since $\eta(C_r^2)=3r-2$, as long as at least $3r-2$ terms of $RX^{-1}$ remain, their projection under $\psi$ has a nonempty zero-sum subsequence of length at most $r$.
Taking the corresponding positions in $RX^{-1}$, we obtain disjoint nonempty subsequences of length at most $r$ with sum in $rG$ until at most $3r-3$ terms remain.
Let $R'$ be the sequence of their sums over $rG\cong C_{m/r}\oplus C_{2m/r}$.
Since $R$ is zero-sum free and the subsequences are disjoint, $R'$ is zero-sum free.
Moreover,
\[
 |R'|\ge\frac{|R|-5r+4}{r}\ge3\frac mr-2\frac ar-6 .
\]
Since $m/r=(a/r)p$, $\gcd(a/r,6)=1$ and $(a/r)(rG)=aG$, the induction hypothesis applied to $R'$ over $rG$ yields $\Sigma^*(R')+aG=rG$.
Every subsequence sum of $R'$ is a subsequence sum of $RX^{-1}$.
Thus $G=\Sigma^*(X)+rG=\Sigma^*(X)+\Sigma^*(R')+aG\subseteq\Sigma^*(R)+aG$.
\end{proof}

For $g\in G$, let $w(g)=2$ if $g\in2G$ and $w(g)=1$ otherwise.
For $R\in\F(G)$, let $w(R)=\sum_{g\in G}\mathsf v_g(R)w(g)$.
Since $G/2G\cong C_2$, $w(R)$ is even for every zero-sum sequence $R$.
In particular, $w(R)\ge4$ if $\sigma(R)=0$ and $|R|\ge3$.

\begin{lemma}\label{lem:weight}
For each $W\in\{U,V\}$ there is a nonempty $P\mid W$ with
\[
 \sigma(P)=h,\qquad |P|\le m,\qquad w(P)\le m+a-1 .
\]
\end{lemma}
\begin{proof}
\noindent\textbf{(i)}\quad We first prove that there is a decomposition $W=B_1\cdot \ldots \cdot B_l$ with $l\ge2p+1$, $\sigma(B_i)\in K$ and $1\le |B_i|\le2a$ for all $i\in[1,l]$.
The sequences $B_i$, called \emph{blocks}, are required to satisfy the following conditions.
\begin{enumerate}[label=(\alph*),leftmargin=7mm,itemsep=1pt,parsep=0pt,topsep=3pt]
\item At least two blocks contain marked positions.
\item For at least $2p-1$ indices $i\in[1,l]$ we have
\[
 (B_i)_E\ne1\quad\text{or}\quad w(B_i)\le a\quad\text{or}\quad w(B_i)\in\{2,4,\ldots,2a\}.
\]
\item Apart from at most one block, every block without a marked position has length at most $a$ or has even weight at most $2a$.
\end{enumerate}
If $a=1$, then each term of $W$ forms a block and the assertion follows, since $|W|\ge2p+1$ and at least five positions are marked.

Suppose that $a\ge5$.
Then $m\ge25$ and by Proposition~\ref{prop:length} we have $|W|\ge5m/2\ge(2p+2)a$.
If fewer than $2a$ positions of $W$ are marked, we first form a block containing some but not all marked positions.
Indeed, in this case $|S|\le2a-1$ and by \eqref{eq:pairs} we have
\[
 |W|\ge3k-(3m-1)-|S|\ge3m-2a+5\ge(2p+3)a+5 .
\]
Let $g_1,g_2$ be the terms at two marked positions.
Since $W(g_1g_2)^{-1}$ is zero-sum free and $|W|-2\ge3m-2a+3$, it follows from Lemma~\ref{lem:cover} that there is a subsequence $Q\mid W(g_1g_2)^{-1}$ with $\sigma(Q)\in -g_1+K$.
Let $Q$ be such a subsequence of minimal length, allowing $Q=1$ if $g_1\in K$.
If $\pi(g_1Q)$ were not minimal zero-sum, then in a factorization of $\pi(g_1Q)$ the factor containing the prescribed position of $\pi(g_1)$ would be of the form $\pi(g_1Q')$ with $Q'\mid Q$ and $|Q'|<|Q|$.
Then $\sigma(Q')\in -g_1+K$, a contradiction.
Thus $\pi(g_1Q)\in\A(G/K)$, whence $|g_1Q|\le\D(C_a^2)=2a-1$, and $g_1Q$ contains the prescribed position of $g_1$ but not that of $g_2$.

Let $s=1$ if we formed this initial block and $s=0$ otherwise.
We reserve one of the remaining marked positions and form $2p-3-s$ further blocks, each of length at most $a$ and contained in one coset of $2G$.
Indeed, before forming the last of these blocks we still have at least
\[
 |W|-s(2a-1)-1-(2p-4-s)a\ge6a-1
\]
positions apart from the reserved one.
Since $|G/2G|=2$, one coset of $2G$ contains at least $3a-2$ of these terms.
By $\eta(C_a^2)=3a-2$, their projection under $\pi$ has a nonempty zero-sum subsequence of length at most $a$.
The corresponding block in $W$ has weight at most $a$ if its terms belong to $G\setminus 2G$, and even weight at most $2a$ otherwise.

We next form one more block of weight at most $a$ or of even weight at most $2a$.
Apart from the reserved position there are still at least $5a-1$ terms, say $b$ of them in $G\setminus 2G$.
If $b\ge3a-2$, we obtain a block of weight at most $a$ by projecting these $b$ terms under $\pi$.
Otherwise we form $\lfloor b/2\rfloor$ pairs of these terms and let each of the terms in $2G$ apart from the reserved position form a sequence of length one.
If $b$ is odd, the unpaired term remains available for the subsequent blocks.
Thus we obtain at least $5a-1-\lceil b/2\rceil\ge3a-2$ sequences of weight two.
Since $\eta(C_a^2)=3a-2$, the sequence of their sums modulo $K$ has a nonempty zero-sum subsequence of length at most $a$.
The product of the sequences corresponding to these positions is a block of even weight at most $2a$.

Since $\sigma(W)=0$ and each block has sum in $K$, the remaining sequence, including the reserved position, has sum in $K$.
Whenever its length is at least $2a$, Lemma~\ref{lem:prescribed} applied to its projection under $\pi$ yields a block of length at most $a$.
After removing this block the remaining sequence still has sum in $K$.
We proceed until the remaining sequence has length at most $2a-1$ and let it form the last block.

The first $2p-2$ blocks and the block containing the reserved position satisfy (b).
Apart from the initial block, if $s=1$, and the last block, each block has length at most $a$ or even weight at most $2a$.
Since the initial block contains a marked position if $s=1$, this proves (c).
If $s=1$, then the initial block and the block containing the reserved position both contain marked positions.
If $s=0$, there are at least $2a$ marked positions and the block containing the reserved position has length at most $2a-1$.
Thus (a) holds in both cases.
The initial block, if $s=1$, and the last block have length at most $2a-1$.
Of the other blocks at most one has length greater than $a$, and its length is at most $2a$.
Thus $(2p+2+s)a\le|W|\le la+(1+s)(a-1)+a$.
Hence $(l-2p)a\ge 1+s$, whence $l\ge2p+1$.

\smallskip
\noindent\textbf{(ii)}\quad Let $x_i=\sigma(B_i)$ for all $i\in[1,l]$.
We assert that there is a subgroup $H$ of order $p$ in $\varphi(K)$ with $|\{i\in[1,l]\colon\bar x_i\in H\}|\ge l-p$.
Let $1\ne Q\mid W$ with $|Q|\le m$ and $\sigma(\bar Q)=0$.
By Part~1 of Lemma~\ref{lem:joint} there is a nonempty $Q'\mid UVW^{-1}$ with $|Q'|\le m$ and $\sigma(\bar Q')=0$.
Thus $|Q|+m\ge |Q|+|Q'|\ge2m+5-\log_2(2m^2)$ by \eqref{eq:f}, whence $|Q|>m/2$.
Indeed, the maximum of $\log_2(2y^2)-y/2$ for $y>0$ is attained at $4/\ln 2$ and is less than five.
Since $|B_i|\le2a<m/2$, we obtain $\bar x_i\ne0$ for every $i\in[1,l]$.
After relabeling if necessary, we may assume that $B_1$ and $B_2$ contain marked positions.
If $-\bar x_1\in\Sigma^*(\bar x_3\cdot \ldots \cdot\bar x_l)$, then a product of blocks containing $B_1$ but not $B_2$ has sum in $G[2]$, a contradiction to Part~2 of Lemma~\ref{lem:joint}.
Thus $-\bar x_1\notin\Sigma^*(\bar x_3\cdot \ldots \cdot\bar x_l)$.
Since $l-2\ge2p-1$, it follows from Part~2 of Lemma~\ref{lem:tools} that there is a subgroup $H$ of order $p$ containing at least $p$ of $\bar x_3,\ldots,\bar x_l$.
If at least $p-1$ of $\bar x_3,\ldots,\bar x_l$ belonged to $\varphi(K)\setminus H$, their subsequence sums, including zero, would represent all cosets of $H$, since $\varphi(K)/H\cong C_p$.
Similarly, the subsequence sums of the terms in $H$ would cover $H$.
Thus $-\bar x_1\in\Sigma^*(\bar x_3\cdot \ldots \cdot\bar x_l)$, a contradiction.
Hence at most $p-2$ of these $l-2$ terms belong to $\varphi(K)\setminus H$.

Let $I=\{i\in[1,l]\colon\bar x_i\in H\}$.
Then $|I|\ge l-p\ge p+1$.
We assert that no $B_i$ with $i\in I$ contains a marked position.
Otherwise let $i\in I$ and $j\ne i$ be such that $B_i$ and $B_j$ contain marked positions.
Since $|I\setminus\{i,j\}|\ge p-1$, the nonzero terms $\bar x_\nu$ with $\nu\in I\setminus\{i,j\}$ have a subsequence with sum $-\bar x_i$.
The corresponding blocks together with $B_i$ form a subsequence of $W$ with sum in $G[2]$ containing a marked position of $B_i$ but none of $B_j$, a contradiction to Part~2 of Lemma~\ref{lem:joint}.

\smallskip
\noindent\textbf{(iii)}\quad Since the blocks $B_i$ with $i\in I$ contain no marked position, $\prod_{i\in I}B_i$ is a proper subsequence of $W\in\A(G)$.
Thus the sequence $\prod_{i\in I}x_i$ is zero-sum free.
We have $K\cap\varphi^{-1}(H)\cong C_{2p}$, since $\ker(\varphi)\subseteq K$ has order two and $|H|=p$ is odd.
Since $|I|\ge p+1$, it follows from Part~3 of Lemma~\ref{lem:tools} that there is an element $e$ of order $2p$ in $K\cap\varphi^{-1}(H)$ such that $x_i=c_i e$ for all $i\in I$, with $c_i\in\N$ and $\sum_{i\in I}c_i<2p$.
If $w(B_i)$ is even, then $x_i\in2G$ and $c_i$ is even, since $\exp(2G)=m$ is odd.
Hence $|B_i|\le w(B_i)\le ac_i$ for each $i\in I$ with $w(B_i)\le a$ or with $w(B_i)$ even and $w(B_i)\le2a$.
By (b), there are at least $2p-1-(l-|I|)\ge p-1$ such indices in $I$, since no $B_i$ with $i\in I$ contains a marked position.
We take $p-1$ of these indices.
Since $|I|\ge p+1$, at least two indices of $I$ remain, at most one of which can be exceptional in (c).
Thus there is a further index $i_0\in I$ such that $|B_{i_0}|\le a$ or $w(B_{i_0})$ is even and at most $2a$.
If $w(B_{i_0})$ is even and at most $2a$, then $|B_{i_0}|\le w(B_{i_0})\le ac_{i_0}$.
Otherwise $|B_{i_0}|\le a\le ac_{i_0}$, whence $w(B_{i_0})\le2a$.
In this case $w(B_{i_0})\le ac_{i_0}$ for $c_{i_0}\ge2$, and for $c_{i_0}=1$ the weight is odd, whence $w(B_{i_0})\le2a-1=ac_{i_0}+a-1$.

Since $\D(H)=p$, some nonempty subset $J$ of these $p$ indices satisfies $\sum_{i\in J}\bar x_i=0$.
Since $\prod_{i\in I}x_i$ is zero-sum free, $\sum_{i\in J}x_i$ is the unique nonzero element $h=pe$ of $G[2]$.
Hence $\sum_{i\in J}c_i\equiv p\pmod{2p}$, and $0<\sum_{i\in J}c_i\le\sum_{i\in I}c_i<2p$ implies that $\sum_{i\in J}c_i=p$.
Consequently $P=\prod_{i\in J}B_i$ has sum $h$ and satisfies
\[
 |P|\le a\sum_{i\in J}c_i=ap=m
 \quad\text{and}\quad w(P)\le a\sum_{i\in J}c_i+a-1=m+a-1 \,.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that \eqref{eq:k} holds.
By Propositions~\ref{prop:reduction} and~\ref{prop:small}, we have $n=2m$ and $\gcd(m,6)=1$.
It follows from Lemma~\ref{lem:weight} that there are nonempty subsequences $P\mid U$ and $T\mid V$ of length at most $m$ with $\sigma(P)=\sigma(T)=h$ and $w(PT)\le2m+2a-2$.
Since $PT$ contains no opposite pair by Part~1 of Lemma~\ref{lem:joint}, every factor of $PT$ has even weight at least four.
Thus for every $f\in\Lset(PT)$ we obtain, in view of \eqref{eq:f},
\[
 2m+5-\log_2(2m^2)\le3f\le \frac34 w(PT)\le\frac32(m+a-1).
\]
It follows that $\log_2(2m^2)\ge(m-3a+13)/2$.
For $a=1$ this contradicts $\log_2(2m^2)<m/2+5$.
For $a\ge5$ we have $m\ge25$ and $a\le m/5$, whence $\log_2(2m^2)\ge m/5+13/2$.
But $m/5+13/2-\log_2(2m^2)$ is positive at $25$ and increasing for $m\ge25$, a contradiction.
Hence $\daleth(G)\le n$, and the lower bound in Section~\ref{sec:intro} proves the assertion.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.


\begin{thebibliography}{10}

\bibitem{Fa-Ga-Wa-Zh-Zh12a}
Y.~Fan, W.~Gao, G.~Wang, Q.~Zhong, and J.~Zhuang, \emph{On short zero-sum subsequences of zero-sum sequences}, Electron. J. Combin. \textbf{19} (2012), no.~3, Paper~31.

\bibitem{Ga-Ge06a}
W.~Gao and A.~Geroldinger, \emph{Zero-sum problems in finite abelian groups: A survey}, Expo. Math. \textbf{24} (2006), 337 -- 369.

\bibitem{Ge-Gr-Sc11a}
A.~Geroldinger, D.J.~Grynkiewicz, and W.A.~Schmid, \emph{The catenary degree of {K}rull monoids {I}}, J. Th\'eor. Nombres Bordx. \textbf{23} (2011), 137 -- 169.

\bibitem{Ge-Gr-Sc11b}
A.~Geroldinger, D.J.~Grynkiewicz, and W.A.~Schmid, \emph{Zero-sum problems with congruence conditions}, Acta Math. Hungar. \textbf{131} (2011), 323 -- 345.

\bibitem{Ge-Li-Ya26a}
A.~Geroldinger, C.~Lin, and W.~Yang, \emph{On the arithmetic of {K}rull monoids with small class groups}, arXiv:2612.09651v2 (2026).

\bibitem{Ge-Yu12a}
A.~Geroldinger and P.~Yuan, \emph{The set of distances in {K}rull monoids}, Bull. Lond. Math. Soc. \textbf{44} (2012), 1203 -- 1208.

\bibitem{Ge-Zh15a}
A.~Geroldinger and Q.~Zhong, \emph{The catenary degree of {K}rull monoids {II}}, J. Aust. Math. Soc. \textbf{98} (2015), 324 -- 354.

\bibitem{Pe87a}
C.~Peng, \emph{Addition theorems in elementary {A}belian groups, {I}}, J. Number Theory \textbf{27} (1987), 46 -- 57.

\bibitem{Sa-Ch07a}
S.~Savchev and F.~Chen, \emph{Long zero-free sequences in finite cyclic groups}, Discrete Math. \textbf{307} (2007), 2671 -- 2679.

\bibitem{Sc16a}
W.A.~Schmid, \emph{Some recent results and open problems on sets of lengths of {K}rull monoids with finite class group}, in \emph{Multiplicative Ideal Theory and Factorization Theory}, Springer Proc. Math. Stat., vol.~170, Springer, Cham, 2016, 323 -- 352.

\bibitem{Wa-Zh17a}
C.~Wang and K.~Zhao, \emph{On zero-sum subsequences of length not exceeding a given number}, J. Number Theory \textbf{176} (2017), 365 -- 374.

\bibitem{Zh-Ho26a}
K.~Zhao and S.~Hong, \emph{On zero-sum subsequences over finite abelian groups of length not exceeding a given number}, Colloq. Math. \textbf{181} (2026), 85 -- 115.

\end{thebibliography}
\end{document}